\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Uniform decorrelation on logarithmic-width Ising spin-glass strips},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, Ising spin glass, strip, ground states}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Uniform decorrelation on logarithmic-width\\Ising spin-glass strips}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25113102}\end{center}
\begin{abstract}
For independent fair unit couplings in a free Ising strip of width \(2\le w\le c\log r\), \(c<1/4\), the mean absolute spin correlation across \(r\) columns tends to zero uniformly in temperature. At zero temperature the correlation in the uniform ground-state mixture is exactly zero with probability tending to one for \(c<2/(11\log 2)\). We give an explicit bound under a conditional lower bound on both sign probabilities. The proof constructs cuts of zero energy cost using the Gibbs weights on both sides of a block. A fractional moment of a penalized partition function controls the resulting dependence. A biased example shows the limitation of the logarithmic width scale across sign laws.
\end{abstract}

\section{Introduction}

How wide can a strip be if two distant spins are to lose their correlation even at zero temperature? In a finite Ising model the answer depends on degeneracy. If the only ground states are a configuration and its global reversal, their spin products agree everywhere. With unit couplings of either sign, a whole part of the strip can sometimes be reversed at no cost. To obtain exact cancellation one must pair the ground states with their correct multiplicities.

We consider a free rectangle of the square lattice with \(w\ge2\) rows, no magnetic field and nearest-neighbor couplings in \(\{-1,1\}\). Take two spins in arbitrary rows separated horizontally by \(r\) lattice spacings. For independent fair signs we prove that their mean absolute Gibbs correlation goes to zero as \(r\to\infty\) whenever \(w\le c\log r\) for any fixed \(c<1/4\). The bound is uniform over rectangle lengths and marked positions, including the free boundaries. It holds from infinite temperature down to the uniform measure on all ground states. In that last measure we prove exact cancellation with probability tending to one in the slightly larger range \(c<2/(11\log 2)\). All logarithms are natural.

The proof works for dependent signs if either sign has conditional probability bounded below given all the other bonds. The width constant then depends on the lower bound. For independent signs sufficiently biased toward \(+1\), the signed disorder average of the correlation between two bulk marks has positive limit inferior at a fixed low temperature once \(w\ge C\log r\) for large enough \(C\). This follows by adapting the random contour estimate of Horiguchi and Morita \cite{HM}. The larger-width behavior of independent fair signs, including the square geometry, is left open.

Poulter and Blackman \cite{PB} give an exact algorithm for ground-state spin correlations in the binary model. For atomless disorder on tubes of fixed cross section, forced columns can instead lead to uniqueness of the ground-state pair \cite[Theorem A and Section 3]{tube}. At positive temperature a product over disjoint cuts gives decay on sufficiently narrow strips, as in the Gaussian example following Corollary 2 of \cite{cut}. Its direct worst-case estimate for unit couplings degenerates as the temperature decreases.

We place one cut in each of a sequence of five-column blocks. A cut is balanced when its crossing bonds contribute zero net energy. We choose favorable sign patterns after seeing the exterior on \emph{both} sides of the block. Thus even with independent bonds the favorable events cannot simply be multiplied. Flipping the spins beyond the first balanced cut pairs opposite marked products at equal weight. At zero temperature we show that with high probability every ground state has such a cut. At positive temperature we charge one unit of energy for each balanced cut. The penalized partition function divided by the original one bounds the probability of having no balanced cut, hence the absolute correlation. We introduce the charges successively. A small power of the ratio changes by a bounded factor when the next block is resampled, allowing the local estimate to be used at every step.

\section{A uniform strip bound}

Let \(H(\sigma)=\sum_{xy}J_{xy}\sigma_x\sigma_y\) be the reward, with the sum over the edges of the rectangle. Write \(\langle\cdot\rangle_\beta\) for expectation at fixed bonds under weights \(e^{\beta H}\), with the uniform measure on the maximizers of \(H\) at \(\beta=\infty\). Write \(\Prob,\E\) for the law and expectation of the bonds.

Let the marks be \(u,v\), with \(v\) lying \(r\ge1\) columns to the right of \(u\). In the closed interval between their columns, take \(n=\lfloor(r+1)/5\rfloor\) consecutive disjoint groups of five columns starting at the column of \(u\). Each group has \(B=9w-5\) internal edges, including those within its first and last columns. Suppose that on those internal edges
\begin{equation}\label{floor}
 \Prob(J_e=s\mid (J_f)_{f\ne e})\ge\rho>0\quad\text{almost surely},\qquad s=\pm1 .
\end{equation}
No condition is imposed on bonds elsewhere. In particular they may be fixed.

\begin{theorem}\label{main}
Under \eqref{floor}, set
\[
 p=2^{3w+\lfloor w/2\rfloor}\rho^B,\quad
 d=8(1+e^{-4})^{5w},\quad b_0=\frac{p}{8eB},\quad
 b=\frac{b_0}{d(1+10w\log 2)} .
\]
For every \(0\le\beta\le\infty\),
\begin{equation}\label{decay}
 \E\big|\langle\sigma_u\sigma_v\rangle_\beta\big|
 \le \exp\big\{-n\min(b,e^{-4(w+1)})\big\}.
\end{equation}
For \(n\ge1\),
\begin{equation}\label{exact}
 \Prob\big(\langle\sigma_u\sigma_v\rangle_\infty\ne0\big)
 \le e^{-n b_0/2}.
\end{equation}
For any fixed \(\rho>0\) both bounds tend to zero if \(w=o(\log r)\). For fair independent signs, \eqref{decay} tends to zero if \(w\le c\log r\) with \(c<1/4\), and \eqref{exact} does so if \(c<2/(11\log2)\).
\end{theorem}

The restriction \(w\ge2\) matters. On a chain every bond can be satisfied simultaneously, so the absolute correlation at zero temperature is one at every separation.

\subsection{Cuts and cancellation}

Index the groups from left to right. Within each group number columns from 1 to 5 and rows from the top down. The left side of cut \(C_k\) contains all sites up to and including column 3 of group \(k\) in each row, with one exception. For odd \(w\) it stops at column 2 in the top row. Let \(C_k\) consist of the edges between the two sides. The cut has even size \(m=w\) or \(w+1\). In the odd case list first the horizontal edge of row 1, then the vertical edge of column 3, followed by the horizontal edges of rows 2 through \(w\). In the even case just use row order.

Write \(S_k=\sum_{xy\in C_k}J_{xy}\sigma_x\sigma_y\) and \(I_k=\mathbf1_{\{S_k=0\}}\). Reversing all spins to the right of \(C_k\) negates \(S_k\) and \(\sigma_u\sigma_v\). Every other cut sum stays the same. On configurations with a balanced cut, reverse at the first such cut. This weight-preserving involution pairs opposite spin products, including in the ground-state measure. For finite \(\beta\) put
\[
 Z_k=\sum_\sigma\exp\left\{\beta\left(H(\sigma)-\sum_{i=1}^k I_i(\sigma)\right)\right\}.
\]
The configurations with no balanced cut have unchanged weights, so
\begin{equation}\label{cancel}
 \big|\langle\sigma_u\sigma_v\rangle_\beta\big|
 \le \left\langle\mathbf1_{\{\sum I_k=0\}}\right\rangle_\beta
 \le Z_n/Z_0 .
\end{equation}

For \(0\le\beta\le2\) we can use all cuts directly. Their reversals generate a free action of \((\mathbb Z/2)^n\), since any nonempty collection of reversals changes the spin products along the corresponding cuts. Relative to a representative of each orbit the reversal signs are independent with conditional means \(\tanh(\beta S_k)\), using the representative's cut sums. The marked product changes by the product of those signs. Its conditional mean therefore has modulus at most
\[
 \tanh(2(w+1))^n\le \exp\{-n e^{-4(w+1)}\}.
\]
Here \(1-\tanh x\ge e^{-2x}\) for \(x\ge0\). Averaging proves the required estimate in this range.

\subsection{Forcing a loss in one group}

For \(2\le\beta<\infty\) let \(G_k=\beta^{-1}\log Z_k\). At infinity let \(G_k\) be the maximum of \(H-\sum_{i=1}^k I_i\). Each loss \(\Delta_k=G_{k-1}-G_k\) lies in \([0,1]\).

\begin{lemma}\label{loss}
Conditionally on all bonds outside the internal edges of group \(k\), with probability at least \(p\) we have
\[
 \Delta_k\ge a,\qquad
 a=\begin{cases}
 [d(1+10w\log2)]^{-1}&(2\le\beta<\infty),\\
 1&(\beta=\infty).
 \end{cases}
\]
\end{lemma}

\begin{proof}
For finite \(\beta\) sum over the exterior spins in \(Z_{k-1}\). The resulting weight of a group assignment is its internal Boltzmann weight times separate factors on columns 1 and 5. Indeed, the two exteriors are disconnected and the earlier penalties involve only the left exterior. Choose a maximizing vector for each factor. Multiply the spins at each of these columns by the corresponding vector, transforming every internal bond by the product of its endpoint multipliers. In these coordinates both exterior factors are maximized at all plus. There are \(2^{3w}\) extensions of the multipliers to the internal columns.

For each extension prescribe positive signs off the cut. Pair successive cut edges, starting with the first two, and choose opposite signs within each pair. For odd \(w\) require in addition that cut edges 2 and 3 have opposite signs. This leaves \(2^{\lfloor w/2\rfloor}\) choices of cut signs. The original bond patterns obtained this way are distinct. The internal graph with the cut removed has two connected components, each meeting a column with fixed multipliers. The original off-cut signs therefore determine the extension uniquely. By \eqref{floor} each pattern has conditional probability at least \(\rho^B\), by revealing one sign at a time and averaging over unrevealed signs. The union has conditional probability at least \(p\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=7mm,y=-6.5mm,
 lattice/.style={draw=black!38,line width=.6pt},
 positivebond/.style={draw=blue!70!black,line width=1.55pt},
 negativebond/.style={draw=red!75!black,line width=1.55pt,dash pattern=on 3pt off 1.6pt}]
\foreach \offset/\height in {0/4,8/5}{
 \begin{scope}[shift={(\offset,0)}]
 \ifnum\height=4
  \foreach \y in {1,3}{\fill[orange!24] (3,\y) rectangle ++(1,1);}
 \else
  \fill[orange!24] (2,1) rectangle (3,2);
  \foreach \y in {2,4}{\fill[orange!24] (3,\y) rectangle ++(1,1);}
 \fi
 \foreach \x in {1,...,5}{\draw[lattice] (\x,1)--(\x,\height);
   \node[font=\scriptsize,text=black!65] at (\x,.45){\x};}
 \foreach \y in {1,...,\height}{\draw[lattice] (1,\y)--(5,\y);}
 \ifnum\height=4
  \foreach \y in {1,3}{\draw[positivebond] (3,\y)--(4,\y);}
  \foreach \y in {2,4}{\draw[negativebond] (3,\y)--(4,\y);}
 \else
  \draw[positivebond] (2,1)--(3,1);
  \draw[negativebond] (3,1)--(3,2);
  \foreach \y in {2,4}{\draw[positivebond] (3,\y)--(4,\y);}
  \foreach \y in {3,5}{\draw[negativebond] (3,\y)--(4,\y);}
  \draw[thick] (3,2) circle[radius=3.3pt];
 \fi
 \foreach \x in {1,...,5}{\foreach \y in {1,...,\height}{\fill (\x,\y) circle[radius=1.45pt];}}
 \node[font=\small] at (3,5.75){\(w=\height\)};
 \end{scope}
}
\end{tikzpicture}
\caption{Two favorable blocks in the chosen gauge. Thick solid and dashed edges are positive and negative cut bonds, respectively. All thin bonds are positive. Each shaded square forces a defect. Deleting the edges of the shaded squares leaves the circled site isolated in the odd case.}\label{fig}
\end{figure}

Each pair of cut edges belongs to a unit square. In coordinates (column, row), the upper left corners of the selected squares are
\[
 \begin{array}{ll}
 \{(3,2j-1):1\le j\le w/2\}&\text{for even }w,\\
 \{(2,1)\}\cup\{(3,2j):1\le j\le (w-1)/2\}&\text{for odd }w.
 \end{array}
\] These squares have disjoint edge sets, even where two share a vertex (Figure~\ref{fig}). Their bond products are negative. Each forces a defect, an edge with \(J_{xy}\sigma_x\sigma_y=-1\). Since exactly one cut bond in each pair is negative and every off-cut bond is positive, the all-plus assignment has exactly \(m/2\) defects and simultaneously maximizes the two exterior factors. Denote its exterior-summed weight by \(M\).

Every assignment with \(m/2\) defects is balanced. Indeed all edges remaining after deletion of the selected squares' edges must be satisfied. Columns 1 and 2 have one common spin \(A\), and columns 4 and 5 another \(D\). For even \(w\) all sites of column 3 are tied to column 2, so the cut products are \(AD\). For odd \(w\) the top site of column 3 is tied to column 4, and the sites from row 3 down are tied to column 2. Only the site in row 2 of column 3 is free. Its two incident cut edges have opposite signs and their other endpoints both have spin \(D\), so their contributions cancel. The other cut products are \(AD\) and their signs sum to zero. Thus lack of balance costs at least two units of reward.

After deletion there are \(l\le3\) connected components, counting isolates. Fix a spanning forest, one tree per component. A sign at each root and the set of defective forest edges determine all spins. Each forest defect is additional to the \(m/2\) forced defects. Hence
\[
 M\le Z_{k-1}\le 2^l(1+e^{-2\beta})^{5w-l}M\le dM.
\]
In particular the balance probability before the new penalty is at least \(1/d\). Consequently
\[
 \Delta_k\ge-\frac1\beta\log\big(1-(1-e^{-\beta})/d\big)
 \ge \frac{1-e^{-\beta}}{\beta d}\ge\frac1{(1+\beta)d}.
\]
For \(\beta\ge10w\log 2\) use instead \(Z_k\le 2^{5w}e^{-\beta}M\). Balanced assignments incur the penalty, and every unbalanced one already loses at least two units. Thus \(\Delta_k\ge 1-5w\log 2/\beta\ge1/2\), proving the finite-temperature assertion.

At infinity maximize the exterior rewards separately in place of summing the weights. The same construction gives a balanced maximizer, and every unbalanced assignment loses at least two units. The maximum drops by exactly one when we add the penalty.
\end{proof}

\subsection{Iteration with dependent events}

\begin{proof}[Proof of Theorem~\ref{main} for \(\beta\ge2\)]
Set
\[
 F_k=G_0-G_k,\qquad W_k=\exp(-F_k/(4B)).
\]
Fix all bonds outside group \(k\) as in Lemma~\ref{loss}. Replacing the internal bonds changes the reward of any spin configuration by at most \(2B\), and leaves all previous penalties unchanged. Thus \(G_0\) and \(G_{k-1}\) each have oscillation at most \(2B\), for sums as well as maxima. The maximum of \(W_{k-1}\) over the possible replacements is at most \(e\) times its minimum.

Write \(\E_k\) for this conditional bond expectation. For the favorable event \(A_k\) in the lemma,
\[
 \frac{\E_k[W_{k-1}\mathbf1_{A_k}]}{\E_k W_{k-1}}
 \ge p\,\frac{\min W_{k-1}}{\max W_{k-1}}\ge p/e .
\]
Since \(W_k/W_{k-1}=e^{-\Delta_k/(4B)}\le1\), this proves
\[
 \E_k W_k\le\left(1-\frac p e(1-e^{-a/(4B)})\right)\E_k W_{k-1}
 \le \left(1-\frac{pa}{8eB}\right)\E_k W_{k-1}.
\]
We can now take full expectations and iterate from \(W_0=1\). At finite \(\beta\ge2\), \eqref{cancel} and \(Z_n/Z_0=e^{-\beta F_n}\le W_n\) give the bound \(e^{-nb}\).

At infinity the same iteration gives \(\E W_n\le e^{-nb_0}\), so
\[
 \Prob(F_n<2Bnb_0)\le e^{-nb_0/2}.
\]
Evaluating the penalized maximum at any ground state shows that this state has at least \(F_n\) balanced cuts. For \(n\ge1\), outside the exceptional event every ground state therefore participates in the cancellation. This proves \eqref{exact}, hence also \eqref{decay} since \(b\le b_0/2\). When \(n=0\) the latter bound is trivial.

For fixed \(\rho>0\) the rates decrease at worst exponentially in \(w\) up to polynomial factors. For fair signs,
\[
 p=2^{5-6w+\lfloor w/2\rfloor},\qquad
 \lambda=\tfrac{11}{2}\log2+5\log(1+e^{-4})<4 .
\]
Thus \(b_0\) is of order \(w^{-1}2^{-11w/2}\) and \(b\) of order \(w^{-2}e^{-\lambda w}\). The uniform rate in \eqref{decay} is of order \(e^{-4w}\). Since \(n\sim r/5\), these estimates give the stated width ranges.
\end{proof}

\section{What the sign hypothesis permits}

We give a limitation on estimates using only a positive conditional sign floor. The contour weight below is the binary case of the estimate of Horiguchi and Morita \cite[Section 2, (2.12) and (2.14)--(2.19)]{HM}. We include the argument to track the free boundaries and the width dependence.

\begin{proposition}
Take independent signs with \(\Prob(J_e=-1)=\delta\in(0,1/2)\) so small that \(z=2\sqrt{\delta(1-\delta)}<1/30\). Fix finite \(\beta\) with \(2\beta\ge t=\frac12\log((1-\delta)/\delta)\). In a rectangle of \(3r+1\) columns and \(w\) rows mark columns \(r+1,2r+1\) on a middle row. For sufficiently large \(C\), if \(w\ge C\log r\), then
\[
 \liminf_{r\to\infty}\E\langle\sigma_u\sigma_v\rangle_\beta>0 .
\]
\end{proposition}

\begin{proof}
Draw a dual edge across each bond whose endpoint spins disagree, terminating each boundary crossing at its own exterior leaf. Every interior dual vertex has even degree. Split these edges into simple cycles and simple paths between boundary exits. When the marks disagree, some such contour crosses their horizontal segment an odd number of times.

For a prescribed simple contour let \(S\) be the set of crossed bonds. It meets every unit square boundary evenly, hence every cycle evenly since the square boundaries span the cycle space. Thus \(S\) is a cut. On configurations disagreeing across all its edges, flipping one side changes \(H\) by \(2\sum_{e\in S}J_e\). This map is injective, so the Gibbs probability that all these disagreements occur is at most
\[
 \min\left(1,\exp\left\{-2\beta\sum_{e\in S}J_e\right\}\right)
 \le \exp\left\{-t\sum_{e\in S}J_e\right\}.
\]
Its disorder mean is at most \(z^{|S|}\).

Set \(D=\lfloor\min(w,r)/4\rfloor\). A contour of length \(k<D\) crossing the segment cannot reach the boundary. If it crosses oddly, it surrounds one mark and has a crossing within \(k\) horizontal steps of that mark. Indeed the horizontal line through the marks must cross the cycle again beyond the enclosed mark, and the horizontal span is at most \(k\). A specified edge belongs to at most \(2\cdot3^{k-1}\) simple cycles of length \(k\), by tracing from that edge. Hence at most \(4(k+1)3^{k-1}\) short cycles need be counted at length \(k\).

For \(k\ge D\) choose a crossed segment edge, its position and its orientation in the traversal. Extending in the two directions gives at most \(2rk3^{k-1}\) contours. The mean probability of disagreement is therefore bounded, for large \(r\), by
\[
 \sum_{k\ge4}4(k+1)3^{k-1}z^k+\sum_{k\ge D}2rk3^{k-1}z^k
 <\tfrac18+O\big(r(D+1)(3z)^D\big).
\]
The last term tends to zero for sufficiently large \(C\). The asserted correlation bound follows by subtracting twice the mean disagreement probability from one.
\end{proof}

\end{document}